\documentclass{amsart}
\usepackage[margin=0.93in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=blue!50!black,citecolor=blue!50!black,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}

\newcommand{\e}{\mathrm e}
\newcommand{\I}{\mathcal I}
\newcommand{\A}{\mathcal A}

\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\title[Prime cutoffs for Erd\H{o}s problem 1203]{How large must the primes be in Erd\H{o}s problem 1203?}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{21 December 2026}
\subjclass[2020]{Primary 11N37; Secondary 11N36}
\keywords{Erd\H{o}s problem 1203, distinct prime factors, shifted integers, exceptional sets, local lemma}
\hypersetup{pdftitle={How large must the primes be in Erdos problem 1203?},pdfauthor={C. M. Hong}}
\begin{document}
\begin{abstract}
For each positive integer $n$, let $F_y(n)$ be the supremum of $\omega_{\le y}(n+k)\log\log k/\log k$ over integers $k\ge3$, counting distinct prime factors up to $y$. For every $y\ge59$ its exact minimum over positive integers is $9\log\log(223092872)/\log(223092872)$. A computer-assisted proof identifies $24151$ as the first prime after $59$ at which a second minimizing residue class appears. We count integers attaining this minimum on the logarithmic probability scale as $y$ grows with the length of the interval. The same law holds at each larger fixed level and at slowly growing levels. For the count we combine a local lemma with the bounded-independence theorem of Harsha and Srinivasan. For the search restricted to primes $k<p\le y$, we obtain a relative count. Conditional on failure, the numbers of newly successful shifts in disjoint prime intervals have independent Poisson limits after rescaling. The first successful prime has an exponential waiting law. For the search including primes shared by different shifts, we use Bazzi's theorem on disjunctive normal forms to prove a Poisson limit on a time scale computed from the missing prime counts at the initial cutoff. Writing $y=\exp(\exp(cq_A))$ at level $A$, this last result holds when $c^{A/(A-1)}$ stays below $1/2$ by a fixed margin. At the exact minimum this includes $c=0.8$. For almost every starting cutoff on a unit interval of the double logarithm we also determine the exponent of the relative waiting distance. The unrestricted pointwise question of Erd\H{o}s remains open.
\end{abstract}
\maketitle
\raggedbottom
\section{The problem and the prime cutoff}
Write $\omega(m)$ for the number of distinct prime divisors of $m$, and $\omega_{\le y}(m)$ and $\omega_{>y}(m)$ for the counts restricted as indicated. All logarithms are natural, and $\log_j$ denotes $j$ iterations. Put
\[
 w(t)=\frac{\log\log t}{\log t},\qquad g(t)=1/w(t),\qquad
 F(n)=\sup_{k\ge3} w(k)\omega(n+k).
\]
The shifts are integers. Erd\H{o}s problem 1203 \cite{EP} asks whether $F(n)\to\infty$. We use two restricted statistics,
\[
 F_y(n)=\sup_{k\ge3}w(k)\omega_{\le y}(n+k),\qquad
 G_y(n)=\sup_{k\ge3}w(k)\#\{p\mid n+k:k<p\le y\}.
\]
Throughout, $p$ denotes a prime. Thus $G_y\le F_y\le F$. We call a shift a witness at level $A$ if its weighted count exceeds $A$. A prime used by $G_y$ can contribute to at most one shift for a given $n$, since $k$ is then the least non-negative representative of $-n\bmod p$. This simple observation allows us to count failures over \emph{all} shifts.

Even one fixed shift gives divergence in density. Indeed, $F(n)\ge w(15)\omega(n+15)$, and the Hardy--Ramanujan theorem \cite{HR} gives $\omega(n+15)\sim\log\log n$ for almost all $n$. Our question concerns the number of exceptions and how this number depends on the permitted prime factors.

Let $X$ tend to infinity through integers and set
\[
 B=\log X,\qquad L=\log B,\qquad \ell=\log L .
\]
For a fixed $\eta>0$, let $1+\eta\le A=A(X)=o(\ell)$. Define
\begin{equation}\label{scale}
 q_A=A\e^{-1/A}(A-1)^{-1+1/A}
 \left(\frac{L^{A-1}}{\ell}\right)^{1/A},\qquad
 v=cq_A,\qquad y=\exp(\exp v)
\end{equation}
with $c>0$ fixed. The quantity $q_A$ depends on $X$. It satisfies $\ell=o(q_A)$ and $q_A=o(L)$. For an interval $\I$ of $X$ consecutive positive integers, write $\Prob_\I$ for uniform probability.

For $3\le k<y$ put
\[
 t_k=\fl{Ag(k)}+1,\qquad \mu_k=\sum_{k<p\le y}\frac1p,\qquad
 M=\sum_{3\le k<y}\Prob\{\operatorname{Pois}(\mu_k)\ge t_k\}.
\]
Here $\operatorname{Pois}(u)$ denotes a Poisson variable of mean $u$. Only its one-dimensional distribution enters the formula. The divisibility counts at different shifts are dependent.

Our main result for $F_y$ is Theorem~\ref{full}. Put $P=223092870$, the product of the first nine primes. For every $y\ge59$ its minimum is $A_0=9w(P+2)=1.384012740399\ldots$. For $0<c<1$ and $A_0\le A=o(\ell)$ we prove
\[
 \Prob_{[X,2X)}(F_y\le A)=\exp\{-B^{c^{A/(A-1)}+o(1)}\}.
\]
At $A=A_0$ this counts exact minimizers. Restricting attention to $k<p$ first gives more precise laws, including the distribution of the next successful prime. Section~\ref{allprime} then treats primes shared by many shifts. Theorem~\ref{firstextra} classifies the first extra minimizer.

\begin{theorem}[Prime cutoffs]\label{main}
Uniformly over the location of $\I$ the following hold.
\begin{enumerate}
\item For $0<c<1$, put $\alpha=c^{A/(A-1)}$. For each fixed $\rho>0$,
\begin{equation}\label{pois}
 -\log\Prob_\I(G_y\le A)=M+O_{\eta,c,\rho,A(\cdot)}(B^\rho),\qquad M=B^{\alpha+o(1)}.
\end{equation}
In particular $-\log\Prob_\I(G_y\le A)\sim M$ and
\begin{equation}\label{law}
 \Prob_\I(G_y\le A)=\exp\{-B^{\alpha+o(1)}\}.
\end{equation}
The implied constant and the threshold for $X$ may depend on the chosen function $A(\cdot)$, in particular on the rate at which $A(X)/\ell\to0$. Both are independent of the interval's location. The error in \eqref{pois} concerns the logarithm and need not give a relative approximation to the probability itself.
\item For $c\ge1$,
\begin{equation}\label{upper}
 \Prob_\I(G_y\le A)\le \exp\{-B\exp(-q_A)\}.
\end{equation}
\end{enumerate}
For $\I=[X,2X)\cap\mathbb Z$, if $\sqrt{\ell}=o(A)$ then \eqref{law} also holds with $F_y$ in place of $G_y$. The upper bound \eqref{upper} holds for both $F_y$ and $F$ throughout the original range and on every $\I$.
\end{theorem}

\paragraph{How much farther must a failed search go?}
Theorem~\ref{rel} gives a relative formula by retaining a correction for the first $\lfloor B^4\rfloor$ shifts. For $0<c<1$, Corollary~\ref{waiting} uses the derivative $M'$ of the Poisson tail sum over shifts $k>B^4$ under a common increase of their means. Adding reciprocal prime mass $x/M'$ leaves a fraction $\e^{-x}+O(B^{-\alpha+o(1)})$ of the previous failures unresolved for bounded $x\ge0$. Theorem~\ref{process} gives the corresponding law on the prime scale itself. For example, of the searches still unsuccessful at $y$, a fraction tending to $1-\e^{-1}$ succeed by $y+D_y$. These results concern the restricted search $G_y$. Section~\ref{clock} returns to $F_y$ itself. When $\limsup\alpha<1/2$, Theorem~\ref{arrivals} gives independent Poisson limits after a change of time determined entirely by the old search.

\paragraph{What the lower bound rules out.}
Fix $0<c<1$ and $0<\gamma<1-c$. By \eqref{law}, the proportion of integers missed by a search using only $k<p\le y$ exceeds $\exp(-B^{\alpha+\gamma})$ for all sufficiently large $X$, even if every shift is tested.

For $0<c<1$, formula \eqref{law} is unchanged if we also require $F>A$. Indeed \eqref{upper}, applied to $F$, excludes at most a proportion $\exp(-B^{1-o(1)})$, negligible compared with \eqref{law}. The same applies throughout the range of Theorem~\ref{full} for $F_y$. Thus the estimate counts integers admitting an unrestricted witness but no witness detected by the restricted test. The theorem describes a change in the scale of the exceptional count. At every fixed $c>0$ the failure proportion tends to zero, including for $c<1$. The change is in how rapidly it vanishes. For instance at $A=2$ and $c=1/2$ one has $q_A=2\e^{-1/2}\sqrt{L/\ell}$ and the exponent $\alpha$ is $1/4$. The endpoint $c=1$ in part 2 uses a second-order estimate in the proof.

\begin{corollary}[Lower quantiles for all primes up to $y$]\label{quant}
Let $T\to\infty$, $T=o(\ell)$ and $\log_2 y=L^{1-1/T}$. Fix $0<\delta<1$ and rank the $X$ values $F_y(n)$, $X\le n<2X$, in increasing order, retaining ties. At rank
\[
 r_\delta=\ceil{X\exp(-B^\delta)}
\]
the value is $(1+o(1))T$. At the same rank in the separately ordered list of unrestricted values $F(n)$ the value divided by $T$ tends to infinity.
\end{corollary}
This concerns a vanishing fraction of the sample, although $r_\delta=X^{1-o(1)}$. It gives no estimate for the minimum at rank one.

\begin{corollary}[Primes required by every successful shift]\label{five}
Let $T\to\infty$, $T=o(\ell)$ and fix $0<\eps<1$. Define
\[
 v_\pm=L^{1-(1\mp\eps)/T},\qquad y_\pm=\exp(\exp v_\pm).
\]
For sufficiently large $X$ the following statements hold.
\begin{enumerate}
\item Outside at most $X\exp(-B\e^{-v_+})$ integers in $[X,2X)$, some $\exp(L\ell/T)\le k\le2\exp(L\ell/T)$ satisfies
\[
 w(k)\#\{p\mid n+k:k<p\le y_+\}>T+1.
\]
\item For each fixed $0<\delta<1$, at least $X\exp(-B^\delta)$ integers in the same interval satisfy
\[
 F_{y_-}(n)\le (1-\eps/2)T,\qquad G_{y_+}(n)>T+1 .
\]
For each such integer, every shift with $w(k)\omega(n+k)\ge T$ requires at least $(\eps/2)Tg(k)$ distinct prime factors above $y_-$. A witness can be chosen in the block in part 1 with at least $(\eps/2+o(1))L$ prime divisors in $(y_-,y_+]$.
\end{enumerate}
\end{corollary}
For example, take $T=\log_5 X$. Since $T\le\log_5 n<T+1$ throughout the interval for large $X$, the same conclusions about existence and necessity hold for the target $\log_5 n$. This example illustrates how slowly the target may grow. The proof gives no practical starting value of $X$.

\paragraph{Relation to earlier work.}
As of 21 December 2026, the comparison with Yu covers the three public records \cite{Yu0,Yu1,Yu}. The detailed comparison below concerns the proof in \cite{Yu}.
Tao and Ter\"av\"ainen \cite{TT} and Lau \cite{Lau} study simultaneous upper bounds at consecutive integers for infinitely many starting points. Yu's interval results concern the number of exceptions. In our notation \cite[Theorem 1]{Yu} gives $\Prob_\I(F\le A)\le\exp(-B\e^{-c q_A})$ for fixed $A>1$ and fixed $c>1$. Yu also proves $F(n)>1$ for every $n$. The endpoint addressed here is $c=1$ in the interval estimate.

Our upper bound uses the same shift scale and a similar range of primes as \cite[pp.~2--4]{Yu}. Yu takes $H=\fl{\exp(L\ell/(A-1))}$, shifts from $3$ to $H+2$ and primes $H^3<p\le\exp(\exp(dq_A))$ with $1<d<c$. His polynomial combines squared deviations on disjoint blocks, then passes from a conditioned Bernoulli model to integers by the Chinese remainder theorem. Thus his proof already detects witnesses using only primes larger than the shift. We work directly with independent residues at the primes, retain the next term at the endpoint, and allow $A$ to grow. The main additional question is how frequently \emph{all} shifts fail below the cutoff. The lower bound for this event and the approximation \eqref{pois} require control of the effect of previous failures on each new shift. They give no lower bound for failures of the unrestricted test.

Hong \cite{Maxima} studies the unrestricted maximum, including both signs of the shift. At the lower fraction $\exp(-B^\delta)$ on $[X,2X)$ that work bounds the unrestricted quantile between positive constants times $\ell$, complementing Corollary~\ref{quant} for the truncated quantile. At larger cutoffs, its Theorem 28 gives the quantile of $F_y$ to additive error $o(1)$ for $y=\exp(B^\lambda)$ with $0<\lambda\le1-\delta$. Our proofs do not assume those estimates. Both papers use congruence transfer, with different prime ranges and levels.

\section{The optimal block of shifts}
Let
\[
 \alpha=c^{A/(A-1)},\qquad h=\frac{\alpha L\ell}{A-1}.
\]
The integer threshold $t_k$ corresponds to a strict exceedance. For $c$ in a fixed compact subinterval of $(0,\infty)$, $h/L\to\infty$, $\log h=\ell+O_\eta(\log\ell)$, and $\alpha$ stays bounded above and away from zero. For $D>1$ write
\[
 t(D)=AD/\log D,\qquad
 J(D)=D-t(D)\log(t(D)/(\e v)).
\]
The $D$ term counts available shifts in a block of size $\e^D$, and the second term is a factorial estimate for the probability of enough hits at one shift.

\begin{lemma}\label{opt}
One has $J(h)=(\alpha+o(1))L$ and $\sup_{D\ge2}J(D)\le(\alpha+o(1))L$. For $V=v+O(1)>0$,
\begin{equation}\label{Lambda}
 \sum_{3\le k<y} \frac{V^{t_k}}{t_k!}
 \le \exp((\alpha+o(1))L).
\end{equation}
The same estimate holds with $t_k-1$ in place of $t_k$. If either sum is restricted to $k\le B^4$, its upper bound improves to $B^{o(1)}$.
\end{lemma}
\begin{proof}
Put $r=1-1/A$. Then $v=A\e^{-1/A}h^r/\ell$, whence the exact identity
\begin{equation}\label{identity}
 \frac{J(D)}{L}
 =\alpha\,\frac{D}{h}\frac{\ell}{\log D}
 \left(1-\log(D/h)+\frac1r\log\frac{\log D}{\ell}\right).
\end{equation}
For $D/h$ in a compact subinterval of $(0,\infty)$ this is
$\alpha(D/h)(1-\log(D/h))+o(1)$ uniformly, with maximum $\alpha+o(1)$. If $D/h\to0$ and $D\ge\sqrt h$ the positive part is $o(1)$ by the same identity. For $2\le D<\sqrt h$ use $J(D)\le D+v$, since $t\log(\e v/t)\le v$. If $D/h\to\infty$ the bracket is eventually negative, as $\log(\log D/\ell)=o(\log(D/h))$ in this range. These arguments also apply to $V$ by changing $c$ by a factor $1+O(1/v)$.

Group shifts by $d\le\log k<d+1$ for integral $d$. For $d\ge3$ and $t(d)>V$ the factorial bound $u!\ge(u/\e)^u$ and monotonicity of $u\log(\e V/u)$ for $u>V$ give a block bound $\exp(1+J_V(d))$ for $t_k$, where $J_V$ uses $V$. For $t_k-1$ one may instead bound by the same estimate times $\exp(O(\log(2+t_k)+\log(2+V)))=\exp(o(L))$, by moving the real argument down by at most one. If $t(d)\le V$, inversion of $d/\log d$ gives $d\ll 1+(V/A)\log(2+V/A)=o(L)$, since $(\ell/A)\exp(-\ell/A)\to0$. Use $\exp(1+d+V)$ there. Bounded $d$ cause no difficulty. Finally, there are $O(\exp v)=\exp(o(L))$ blocks and $\log(2+\max_{k<y}t_k)=o(L)$.
For $k\le B^4$ all blocks have $d\le4L=o(h)$, giving the last assertion.
\end{proof}

\subsection*{Precision of the exponent}
Let $J_* = \max_{D\ge2}J(D)$. For $0<c<1$ we have
\begin{equation}\label{sharp}
 J_*-v-O_{\eta,c}(L\ell/v+\ell)\le\log M\le J_*-v+O_{\eta,c}(\ell).
\end{equation}
Indeed, the proof of Lemma~\ref{opt} localises every maximiser to $D/h\to1$, since $z(1-\log z)$ has a unique maximum at one. The blocks with $d/h\notin[1/2,2]$ contribute at most $\exp(J_*-aL)$ for some $a>0$ by the same proof and the Poisson factorial moment bound $\Prob(\operatorname{Pois}(u)\ge t)\le u^t/t!$. In the remaining blocks $t_k\asymp L$, $\mu_k=v-\log d+O(1)\le v$ by Mertens' estimate, and $v=o(L)$. The tail is at most twice its first term. Bounding its power by $v^{t_k}$, keeping $\e^{-\mu_k}$, and summing over $O(h)$ blocks proves the upper bound. For the lower bound take a maximiser $D$ and $\e^D\le k\le 2\e^D$. Then $t_k=t(D)+O_\eta(1)$ and $\mu_k=v-O_\eta(\ell)$. Keeping just the first term and using Stirling's formula costs $O_{\eta,c}(L\ell/v+\ell)$ in the logarithm. This proves \eqref{sharp} and $M=B^{\alpha+o(1)}$.

For fixed $A,c$, \eqref{identity} gives $J_*/L=\alpha+O_{A,c}(\log\ell/\ell)$ by uniform expansion on $1/2\le D/h\le2$. Convergence can be slow. With $\ell=30$, $A=1.5$ and $c=0.7$, evaluation at $D=1.469h$ gives $J(D)/L\simeq0.424535$ against $\alpha=0.343$. This compares two analytic expressions, without estimating the actual proportion at that $X$.

\section{Transfer and the endpoint upper bound}
We use the Chinese remainder theorem (CRT) to pass from independent uniform residues at distinct primes to actual integers. We give details also for the reverse estimate, where an absolute error small compared with the rare avoidance event is needed.

\begin{lemma}[Transfer]\label{crt}
Select at most $m$ distinct shifts from a finite list. For each prime $p\le y$ prescribe a subset of these shifts, called eligible at $p$, with distinct residues modulo $p$. Mark the pair $(k,p)$ when $k$ is eligible and $p\mid n+k$. In the independent residue model one replaces $n\bmod p$ by an independent uniform residue for each $p$. If $n$ is uniform on a progression of length $N_0$ whose step is coprime to the primes, the probability of any event determined by the marks differs from that in the independent residue model by at most
\[
 2(1+3^R)(mV)^R/R!+(10my)^R/N_0
\]
for any integer $R\ge1$, where $V\ge\sum_{p\le y}1/p$.
\end{lemma}
\begin{proof}
For the indicator $f$ and actual set of marks $E$, expand
\[
 f(E)=\sum_{C\subseteq E}a_C,\qquad
 a_C=\sum_{D\subseteq C}(-1)^{|C|-|D|}f(D).
\]
Extend $f$ arbitrarily to impossible mark sets with values in $[0,1]$. Then $|a_C|\le2^{|C|}$. Retaining $|C|<R$ makes an error at most $(1+3^R)\binom{|E|}R$, since every smaller subset when $|E|\ge R$ is contained in some $R$-subset. The expectation of the binomial coefficient in the model is at most $(mV)^R/R!$, by expanding over distinct primes. A prescribed collection of marks is either incompatible in both experiments or specifies a single residue class modulo a product of distinct primes. Thus each term has error at most $1/N_0$. Summing over the retained terms and the $R$th binomial moment gives the assertion.
\end{proof}

\subsection*{Many witnesses in the model}
To prove \eqref{upper} for $c\ge1$, take $h=L\ell/(A-1)$ and use only primes up to $y_0=\exp(\exp v_0)$ with $v_0=(1-\ell^{-3})q_A$. In this section write $v,y$ for $v_0,y_0$ except when explicitly evaluating at $q_A$. Take the shifts $\e^h\le k\le2\e^h$ and primes $4\e^h<p\le y$. Let $S$ count shifts with at least $t=\fl{Ag(2\e^h)}+1$ hits. Every such shift certifies $G_y>A$. There are $N\sim\e^h$ shifts and the sum $\mu$ of $1/p$ over these primes is $v-O(\ell)$ by Mertens' estimate. In particular $\mu\sim v$ and $t=t(h)+O(1)\asymp L$. The probability of exactly $t$ hits at any one shift is at least
$(1-o(1))\e^{-\mu}\mu^t/t!$.
Indeed, factor out the probability of no hits and use the odds $1/(p-1)\ge1/p$. In $t$ draws from the weights $1/(p\mu)$, the probability of a repeated prime is $O(t^2/(\e^h\mu))=o(1)$.
Stirling's formula gives for $\lambda=\E S$ in the model
\begin{equation}\label{mean}
 \log\lambda\ge J(h)-v-O_\eta(L\ell/v+\ell).
\end{equation}
Write $u=\log(\ell/(A-1))/\ell$. Then $u>0$, $Au=o(1)$, and at $v=q_A$ formula \eqref{identity} gives
\[
 J(h)/L=\frac{1+r^{-1}\log(1+u)}{1+u}
 \ge 1+\frac{u}{3(A-1)}
\]
for large $X$, by $\log(1+u)\ge u-u^2/2$. Here $u/(A-1)\gg\ell^{-2}$ eventually. Decreasing $v$ to $v_0$ costs $O_\eta(L/\ell^3)$ in $J(h)$. The other errors in \eqref{mean} are $o(L/\ell^2)$ since $v_0$ exceeds every fixed power of $\ell$. Consequently
\begin{equation}\label{endpoint}
 \log\lambda\ge L-v_0+c_0L/\ell^2.
\end{equation}
Here $c_0>0$ is a constant.

\subsection*{Moments}
We use negative association in the sense of Joag-Dev and Proschan \cite{JP}. For a single prime the hit indicators are negatively associated. For increasing functions of disjoint sets of indicators, subtract their values at zero. The residual functions are nonnegative with product zero. Independent unions preserve the covariance inequality by conditioning on one group and applying the inequality to the two conditional averages on the other. Decreasing functions satisfy the same pairwise inequality by changing signs. The success indicators use disjoint groups of coordinates and are increasing. Applying the inequality successively to the positive exponential factors gives
\[
 \E\exp(z(S-\lambda))\le\exp(\lambda(\e^z-1-z)),\qquad z\in\mathbb R .
\]
For even $m\le\lambda$ take $z=\pm\sqrt{m/\lambda}$ and use $\e^z-1-z\le z^2$ for $|z|\le1$. Adding both estimates and retaining the $m$th term gives
$\E(S-\lambda)^m\le 2(\e^2m\lambda)^{m/2}$.

Put $R=\fl{B/(4\log y)}$. Let $m$ be the largest even integer up to $R/(20\log(2N))$. Then
\[
 m(v+O(1))/R=o(1),\qquad
 R\log(10my)\le B/3,\qquad
 m\log(2N)\le R/2,\qquad m=o(\lambda).
\]
These follow from $v_0=o(L)$, $h\gg L$ and \eqref{endpoint}. Lemma~\ref{crt} with $N_0=X$ and $V=v+O(1)$ transfers each joint success probability on up to $m$ shifts with error at most $\e^{-R}$. In expanding the centred moment about the model mean, repeated indicators collapse, and the sum of absolute coefficients is at most $(N+\lambda)^m\le(2N)^m$. Thus
\[
 \Prob_\I(S=0)\le 2(\e^2m/\lambda)^{m/2}+\e^{-R/2}/\lambda^m\le \e^{-m}
\]
eventually. Since $\log m=L-v_0-O(\ell)$, we have $m/(B\e^{-q_A})\to\infty$, proving \eqref{upper}.

\section{Avoiding all witnesses below the cutoff}\label{avoid}
Suppose $0<c<1$. Fix $0<\kappa<\min(1,\rho, c^{(1+\eta)/\eta})$. Put
\[
 K=\ceil{B^\kappa},\qquad P=\prod_{p\le K}p.
\]
Restrict to $n\equiv0\bmod P$ at cost $\log P=O(K)$ by Chebyshev's bound. No prime $p\le K$ can now contribute to $G_y$ since $p>k$ and $p\mid k$ are incompatible. For each shift $3\le k<y$ retain primes $\max(K,k)<p\le y$. We seek simultaneous avoidance of every collection of $t_k$ hits at one shift. Write $\mathcal B$ for this avoidance event. The remainder of the proof must count an event whose probability may be exponentially small even in a positive power of $B$.

\subsection*{A local lemma estimate}
In the independent model a forbidden event $E_i$ specifies one shift and an unordered set of $t_k$ eligible primes hitting it. Write $p_i$ for its probability. Two such events are neighbours if their prime sets intersect. Taking $V=v+O(1)\ge\sum_{p\le y}1/p$, Lemma~\ref{opt} gives
\begin{equation}\label{load}
 \Lambda=\sum_i p_i\le\sum_k V^{t_k}/t_k!\le B^{\alpha+o(1)},
 \qquad
 \sum_{i:\,p\text{ used by }E_i}p_i
 \le \frac1p\sum_k\frac{V^{t_k-1}}{(t_k-1)!}
 \le B^{\alpha+o(1)}/p .
\end{equation}
Call the sum over events using $p$ its load $b_p$. For $K<p\le B^4$ only shifts $k<p\le B^4$ can occur, so the last assertion of Lemma~\ref{opt} gives $b_p\le B^{o(1)}/p$. For $p>B^4$ use \eqref{load}. In particular
\[
 b_p\le B^{-\kappa/2}\quad(p>K),\qquad 4b_p\le B/p\quad(p>B^4)
\]
eventually. As $\max_{3\le k<y} t_k=B^{o(1)}$, the sum of the probabilities of the neighbours of any one event is $o(1)$.

We recall the short local lemma argument \cite{EL}. Conditional on avoiding any subset of the other events, $E_i$ has probability at most $2p_i$. Induct on the size of that subset, first conditioning on avoidance of non-neighbours, which jointly use only other primes. The remaining denominator is at least $1-\sum_{j\sim i}2p_j\ge1/2$ by induction and the union bound. If there are no neighbours in the subset use independence directly. This also proves positivity of the conditioning events by the chain rule. It follows that
\[
 p_*=\Prob_{\rm model}(\mathcal B)\ge\prod_i(1-2p_i)\ge\exp(-4\Lambda).
\]
The argument works unchanged for any subfamily. If $C$ is avoidance of a subfamily and $C^{(-U)}$ drops its events using any prime of a set $U$, restoring those events one at a time gives
\begin{equation}\label{delete}
 \Prob_{\rm model}(C^{(-U)})\le \Prob_{\rm model}(C)
 \exp\left(4\sum_{p\in U}b_p\right).
\end{equation}
Set $b_p=0$ outside the eligible prime range.

\subsection*{Conditional probabilities at large shifts}
The next lemma retains the factor $\e^{-\mu_k}$ lost by simply counting sets of $t_k$ prime divisors. We continue to use the independent residue model with primes $p>K$.

\begin{lemma}[Conditioning on failures at other shifts]\label{conditioning}
For $3\le j<y$, let $U_j$ be the set of primes $\max(K,j)<p\le y$ hitting $j$. Fix $B^4<k<y$. For any subset $S$ of the other shifts in $[3,y)$, put
\[
 C=\bigcap_{j\in S}\{|U_j|<t_j\},\qquad
 Q_k=\Prob\{\operatorname{Pois}(\mu_k)\ge t_k\}.
\]
Uniformly in $k$ and $S$,
\[
 a_k:=\Prob_{\rm model}(|U_k|\ge t_k\mid C)\le (1+O(B^{-2}))Q_k,
 \qquad Q_k\le B^{-2}.
\]
\end{lemma}
\begin{proof}
The local lemma argument gives $\Prob_{\rm model}(C)>0$. For every possible exact value $U$,
\[
 \Prob_{\rm model}(C\mid U_k=U)
 \le \Prob_{\rm model}(C^{(-U)})
 \le \Prob_{\rm model}(C)\exp(B|U|/k).
\]
For the first inequality, on $U_k=U$ the events $C$ and $C^{(-U)}$ coincide, since no prime in $U$ can hit another shift. At each other prime eligible for $k$, excluding the residue for $k$ can only increase the hits at shifts in $S$ under a coupling. Keep the original residue unless it hits $k$, in which case redraw uniformly from the other residues. This preserves every hit at a shift in $S$ and uses independent choices across primes. Avoidance is decreasing. The second inequality is \eqref{delete}.

By Bayes' formula, summing over $U$ and expanding the independent Bernoulli probabilities at this one shift,
\[
 a_k\le\sum_{j\ge t_k}\e^{Bj/k}\Prob_{\rm model}(|U_k|=j)
 \le \e^{-\mu_k}\sum_{j\ge t_k}\frac{\mu_k^j}{j!}\e^{(B+2)j/k}
 \le (1+O(B^{-2}))Q_k .
\]
Indeed $1/(p-1)\le\e^{2/k}/p$ for $p>k$. Also $t_k\gg A L/\ell\gg v$ with $v/t_k=o(1)$ since $(\ell/A)\e^{-\ell/A}\to0$. Thus the successive untilted terms have ratio at most $1/2$. For $u=(B+2)/k$, use $\e^{uj}-1\le uj\e^{uj}$ and sum the resulting geometric majorant from $j=t_k$. The relative excess is $O(u(t_k+1)\e^{ut_k})=O(B^{-2})$, since $t_k\le B^{o(1)}$.

Moreover $Q_k\le B^{-2}$ uniformly for $k>B^4$. Indeed for $D=\log k$ we have $\mu_k\le v$ eventually by Mertens' estimate and
\[
 Q_k\le (\e v/t_k)^{t_k}\le\exp(J(D)-D)\le B^{-2}
\]
by Lemma~\ref{opt}.
\end{proof}

We now obtain
\begin{equation}\label{cost}
 -\log p_*\le M+B^{o(1)}.
\end{equation}
First avoid the shifts $k\le B^4$. This costs at most $B^{o(1)}$ in the negative logarithm by Lemma~\ref{opt} and the local lemma argument. Add the remaining shifts one at a time, taking $S$ in Lemma~\ref{conditioning} to be all previously tested shifts. By the chain rule their total cost is
\[
 \sum_{B^4<k<y}-\log(1-a_k)
 \le \sum_{B^4<k<y}\bigl(a_k+O(a_k^2)\bigr)
 \le (1+O(B^{-2}))M.
\]
Since $B^{-2}M=o(1)$, this proves \eqref{cost}.

For the bound in the other direction let $p_{\rm all}$ denote the model avoidance probability with \emph{all} primes and shifts of $G_y$, without the preliminary congruence. Negative association of the decreasing failure indicators gives
\[
 -\log p_{\rm all}\ge\sum_{3\le k<y}\Prob_{\rm model}(|U_k|\ge t_k)
 \ge M-O(\log y)=M-B^{o(1)},
\]
where $U_k$ here uses all $k<p\le y$. At one shift, replacing each Bernoulli variable of mean $1/p$ by an independent Poisson variable of the same mean costs $O(1/p^2)$ in total variation, by comparing the masses at zero, one and above one. The sum of these costs at this shift is $O(1/k)$. Summing over $k<y$ gives $O(\log y)=B^{o(1)}$. This estimate does not assume independence between shifts.

\subsection*{Transfer at the necessary precision}
For squarefree $d\le X^{1/4}$ coprime to $P$, let $\mathcal B_d$ drop the forbidden events meeting any prime divisor of $d$. Fix a residue modulo $d$. On its intersection with the preliminary progression the sample length is $\gg X/(Pd)\ge X^{2/3}$. The event $\mathcal B_d$ says that no shift succeeds after deleting the primes dividing $d$. We use inclusion--exclusion over \emph{shifts} here, whereas the local lemma used individual prime collections.

Fix $\xi>0$ with $\alpha+5\xi<1$ throughout. Take $m=\ceil{B^{\alpha+\xi}}$ and $R=\ceil{B^{\alpha+3\xi}}$. For any at most $m$ shifts, Lemma~\ref{crt} gives error $\le\e^{-R}$ for their joint success probability. Indeed $mV/R=o(1)$ and $R\log(10my)=o(B)$. The number of intersections used through order $m$ is at most $(1+y)^{m+1}$, whose logarithm is $o(R)$. In the model the total of the $m$-fold intersections is at most $\Lambda^m/m!$. To see this, take one forbidden collection for each of the $m$ shifts. If a prime is repeated between different shifts they cannot both use it, since both shifts are smaller than that prime. Otherwise multiply the probabilities and sum over the choices. The Bonferroni sums of orders $m-1$ and $m$ bracket avoidance in each experiment. Each integer endpoint differs from its corresponding model endpoint by at most $\e^{-R/2}$. The two model endpoints differ by at most $\Lambda^m/m!$. Comparing opposite endpoints uses this width just once and gives
\begin{equation}\label{transfer}
 \left|\Prob_{\rm int}(\mathcal B_d)-\Prob_{\rm model}(\mathcal B_d)\right|
 \le \Lambda^m/m!+\e^{-R/2}=o(p_*)
\end{equation}
uniformly. This is where the lower restriction $p>k$ is essential.

For $d=1$ the set $\A$ of multiples of $P$ in $\I$ satisfying $\mathcal B$ has size $(1+o(1))Xp_*/P$. Thus by \eqref{cost},
\[
 -\log\Prob_\I(G_y\le A)\le M+B^{o(1)}+O(B^\kappa).
\]
We can also apply the same Bonferroni comparison on all of $\I$ without imposing the preliminary congruence or deleting any primes. The full sum of forbidden-event probabilities still satisfies \eqref{load} by Lemma~\ref{opt}. The absolute error is $\le\exp(-B^{\alpha+\xi/2})$ for large $X$, whether or not we have a lower estimate for $p_{\rm all}$. Hence
\[
 \Prob_\I(G_y\le A)\le p_{\rm all}+\exp(-B^{\alpha+\xi/2})
 \le\exp(-M+O(1+\log y)).
\]
Together these prove \eqref{pois} for every fixed $\rho>0$.

For later use, on the progression with $d\mid n+k$ the full avoidance event implies $\mathcal B_d$. Apply \eqref{transfer} and \eqref{delete}, then divide by $|\A|$. Uniformly for the specified $d$ and every integer $k$,
\begin{equation}\label{cond}
 \Prob_{\A}(d\mid n+k)\le\frac{2}{d}\prod_{p\mid d}\exp(4b_p).
\end{equation}

\section{Restoring primes below the shift}
Take $\I=[X,2X)\cap\mathbb Z$.
\begin{lemma}[Primes no larger than the shift]\label{small}
With probability $1-o(1)$ under uniform sampling from $\A$,
\[
 \sup_{k\ge3} w(k)\omega_{\le k}(n+k)\le 30.
\]
\end{lemma}
\begin{proof}
For every $k$ the primes up to $K$ that divide $n+k$ also divide $k$. We use $w(k)\omega(k)\le 6$ for all $k\ge3$, and $w(k)\omega(k)\le 1+o(1)$ as $k\to\infty$. For the first bound put $d=\omega(k)$. If $d\le 16$ use $w(k)\le1/\e$. Otherwise $k\ge d!$, $\log k\ge d(\log d-1)$ and monotonicity of $\log t/t$ for $t\ge\e$ give the bound, using $\log(\log d-1)\le\log d$. The latter calculation also gives the asymptotic bound with the sharper $\log(\log d-1)=o(\log d)$ when $d$ grows. For $k>X$ apply the factorial bound to $n+k\le3k$.

For $K<k\le X$ put $u=\ceil{20g(k)}$, $r=\fl{u/8}$. If $u$ distinct primes in $(K,k]$ divide $n+k$, the product of the smallest $r$ is at most $(3X)^{1/8}\le X^{1/4}$. By \eqref{cond} the probability is at most
\[
 \frac{2}{r!}\left(\sum_{K<p\le k}\frac{\exp(4b_p)}p\right)^r
 \le 2\left(\frac{\e(\log\log k+O(1))}r\right)^r
 \le k^{-2}.
\]
For $K<p\le B^4$ the perturbation costs $O(B^{-\kappa/2}\log\log(B^4))$ by the uniform load bound, and for $p>B^4$ it costs $O(B\sum_{p>B^4}p^{-2})=o(1)$. The last step uses $r\sim(5/2)\log k/\log\log k$ uniformly as $K\to\infty$. The sum of these probabilities is $o(1)$. For $k\le K$ there are no additional primes to count.
\end{proof}

Thus on a fraction $1-o(1)$ of $\A$ we have $F_y\le A+30$. For the last assertion of Theorem~\ref{main} replace $A$ in the lower-bound construction by $A'=A-30$, keeping $y$ fixed. Indeed
\[
 \frac{d}{dA}\log q_A=\frac{1+\ell+\log\ell-\log(A-1)}{A^2},
\]
by differentiating \eqref{scale}. Hence if $\sqrt\ell=o(A)$ then $q_A/q_{A'}=1+o(1)$. For any fixed $c<c'<1$ the cutoff with $\log_2 y'=c'q_{A'}$ is eventually larger than $y$. Apply the construction at $A',c'$ to get $F_y\le F_{y'}\le A$ on a proportion at least $\exp(-B^{(c')^{A'/(A'-1)}+o(1)})$. Let $c'\downarrow c$ and use $F_y\ge G_y$ for the opposite bound. The loss of 30 prevents this argument from treating fixed $A$. Section~\ref{allprime} gives a separate proof down to the exact minimum.

\section{Successful shifts requiring larger primes}
\begin{proof}[Proof of Corollary~\ref{quant}]
For fixed $a>0$ and fixed real $d$, the scale in \eqref{scale} satisfies
\begin{equation}\label{qexp}
 \log q_{aT+d}=\ell-(1/a+o(1))\ell/T .
\end{equation}
Indeed $\log A-(1-1/A)\log(A-1)-1/A=O((1+\log A)/A)$ for $A$ large. Take $0<\xi<1$. With $A=(1-\xi)T$ we have $\log_2 y>q_A$. Thus at most $X\exp(-B^{1-o(1)})$ integers have $F_y\le(1-\xi)T$, fewer than $r_\delta$. Now take $A'=(1+\xi)T-30$ and a fixed $0<c<\delta/4$. Then $\log_2 y<cq_{A'}$. Applying the construction of Section~\ref{avoid} at $A',c$ and Lemma~\ref{small} provides at least $X\exp(-B^{\delta/2})$ integers with $F_y\le(1+\xi)T$. This is more than $r_\delta$. Let $\xi$ tend to zero. For the unrestricted statistic apply \eqref{upper} at $A=aT$ for each fixed $a>0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{five}]
By \eqref{qexp}, $v_+>q_{T+1}$ eventually. The endpoint proof of \eqref{upper} at level $T+1$ uses only the displayed block of shifts and primes above the shift. This proves part 1.

For part 2 choose $0<c<\delta/4$ fixed and take $A'=(1-\eps/2)T-30$. Since $1/(1-\eps/2)<1+\eps$, \eqref{qexp} gives $v_-<cq_{A'}$ eventually. The lower-bound construction and Lemma~\ref{small} give at least $X\exp(-B^{\delta/2})$ integers with $F_{y_-}\le A'+30=(1-\eps/2)T$. Discard the exceptions in part 1, at most $X\exp(-B^{1-o(1)})$. Every shift meeting the target on the remainder must make up a weighted deficit of at least $\eps T/2$ using primes above $y_-$. For the witness from part 1 the additional primes may all be counted within $(y_-,y_+]$, and $Tg(k)\sim L$ uniformly on that block.
\end{proof}

\section{A relative count and the next successful prime}\label{relative}

Fix $0<c<1$. In this section all shifts use the original rule $k<p$ without a preliminary congruence. Put $H=\lfloor B^4\rfloor$, $T=B^{12}$,
$Q_k=\Prob\{\operatorname{Pois}(\mu_k)\ge t_k\}$ and
$M_{>H}=\sum_{H<k<y}Q_k$.
Define $R_H(y)$ in a smaller experiment. Draw independent uniform residues at primes $p\le T$. To each shift $3\le k\le H$ add an independent Poisson number of hits with mean
\[
 \lambda_T=\sum_{T<p\le y}\frac{-\log(1-(H-2)/p)}{H-2}.
\]
Let $R_H(y)$ be the probability that none of these shifts succeeds. The residue part of this experiment uses primes only up to a power of $\log X$.

\begin{theorem}[Relative avoidance probability for $G_y$]\label{rel}
Uniformly over the location of $\I$,
\[
 \Prob_\I(G_y\le A)=(1+O(B^{\alpha-2+o(1)})) R_H(y)\exp(-M_{>H}).
\]
The small shifts retain their dependence through $R_H(y)$. Replacing this factor by independent one-shift probabilities is not asserted.
\end{theorem}
\begin{proof}
We first control the effect of deleting one prime without prescribing any initial residues. In the independent model take a subset of the shifts, delete any set of primes and let $C$ denote avoidance of all successes among the retained shifts. Deletion can only help. With all primes present the simultaneous avoidance probability is at least $\exp(-B^{\alpha+o(1)})$: take residue zero at all primes up to $K$ from Section~\ref{avoid}, at cost $1/P$, and then use the bound on $p_*$. Hence the same lower bound holds for $C$.

Let $Z$ count retained shifts with at least $t_k-1$ hits in the reduced model. Its mean is at most $B^{\alpha+o(1)}$ by Lemma~\ref{opt}. The same bound on the sum of factorial majorants, together with disjointness of prime assignments to different shifts, gives
\[
 \Prob(Z\ge r)\le \E\binom Zr\le (B^{\alpha+o(1)})^r/r!.
\]
Here one selects $t_k-1$ primes at each of $r$ shifts exactly as in the proof of \eqref{transfer}. Since $\alpha$ stays below $1$ by a fixed margin, taking $r=\lceil B\rceil$ and using $Z\le y$ gives $\E(Z\mid C)\le 2B$ eventually. Indeed the tail contributes at most $y\exp(-\Omega(B\log B)+B^{\alpha+o(1)})=o(1)$.

Restoring a prime $p>H$ can spoil avoidance only by hitting a shift counted by $Z$. The conditional chance of this is at most $2B/p$. Thus for a set $U$ of primes exceeding $k>H$, the ratio of the avoidance probability after deleting $U$ to the original probability is at most $\exp(4B|U|/k)$, by restoring one prime at a time. This is uniform over all the retained shift sets.

Now add the shifts $k>H$ one by one after imposing avoidance at $k\le H$. Write $a_k$ for the conditional probability of success at the next shift. The coupling in Lemma~\ref{conditioning} and the preceding ratio bound give
\[
 a_k\le (1+O(B^{-2}))Q_k.
\]
Indeed the proof applies with $4B$ instead of $B$ in the exponential tilt, since every prime eligible for $k$ exceeds $k$. For the other inequality, success is increasing in its own hit indicators, whereas earlier avoidance is decreasing in disjoint coordinates. Negative association gives $a_k$ at least the unconditional model success probability.

For $i=0,2$ write $Q_{k,i}=\Prob\{\operatorname{Pois}(\mu_k)\ge t_k-i\}$. Both tails are at most $B^{-2}$ for $k>H$: use $\mu_k\le v$ and bound $v^{t_k-i}/(t_k-i)!$ by $\exp(J(\log k)-\log k)B^{o(1)}$ as in Lemma~\ref{conditioning}. We have $t_k\to\infty$ uniformly here. Put $D_k=\sum_{k<p\le y}p^{-2}=O(1/k)$. Factoring out the zero-hit probability and counting ordered tuples of distinct primes shows
\[
 a_k\ge \exp(-O(D_k))\left(Q_k-\tfrac12 D_k Q_{k,2}\right).
\]
In fact for $j\ge t_k$ the mass in $\mu_k^j$ lost to repeated primes is at most $\binom j2D_k\mu_k^{j-2}$. Divide by $j!$ and sum, using $1/(p-1)\ge1/p$. Thus the total lower error is $O(B^{-2}\log y)$, since $\sum_{H<k<y}D_k\ll\log y$.

Using $\sum a_k^2\ll B^{-2}M$, $M=B^{\alpha+o(1)}$ and $\log y=B^{o(1)}$, the chain rule gives
\[
 p_{\rm all}=p_H\exp(-M_{>H}+O(B^{\alpha-2+o(1)})),
\]
where $p_H$ is the true independent-residue avoidance probability for the first $H-2$ shifts. For a fixed $\xi>0$ with $\alpha+5\xi<1$, the absolute transfer error on the full interval after \eqref{transfer} is at most $\exp(-B^{\alpha+\xi/2})$. Dividing by $p_{\rm all}\ge\exp(-B^{\alpha+o(1)})$ gives $o(B^{-N})$ for every fixed $N$, uniformly in the interval location.

It remains to compute $p_H$ to relative precision. Put $q=H-2$. For each $p>T$ generate independent Poisson counts at the $q$ shifts with common mean $-\log(1-q/p)/q$. Retaining the first point in a random ordering whenever there is any point gives the correct residue law. Therefore $p_H\ge R_H(y)$. For an upper bound, instead take independent Poisson counts of mean $1/(p-q)$ at each shift and condition on at most one point in total at each prime. The conditional law is exactly the residue law, since each occupied state has odds $1/(p-q)$ relative to the empty state. The conditioning event has probability at least $1-O(q^2/T)$ by the union bound. Before conditioning the means are at least those in $R_H(y)$, and avoidance decreases with the counts. Consequently $p_H\le R_H(y)/(1-O(q^2/T))$. Here $q^2/T=O(B^{-4})$, which is absorbed by the stated error.
\end{proof}

\subsection*{The rate for the restricted search}
For fixed $X,A,y$ define
\begin{equation}\label{rateM}
 M'=\sum_{H<k<y}\Prob\{\operatorname{Pois}(\mu_k)=t_k-1\}.
\end{equation}
This is the derivative at $z=0$ of $M_{>H}$ with $\mu_k$ replaced by $\mu_k+z$ on the same index set. It is a derivative with respect to added mass, since the cutoff itself moves in prime steps.

\begin{corollary}[Waiting time for $G_y$]\label{waiting}
Let $0<c<1$. Given $G_y(n)\le A$, let $P^*(n)$ be the least prime $p>y$ for which $G_p(n)>A$, assigning $+\infty$ if there is none. Uniformly over $\I$ and $0\le x\le K_0$ for each fixed $K_0$,
\[
 \Prob_\I\left(M'\sum_{y<p\le P^*(n)}\frac1p>x
                    \ \middle|\ G_y(n)\le A\right)
 =\e^{-x}+O(B^{-\alpha+o(1)}).
\]
The sum is infinite if the search never succeeds.
\end{corollary}
\begin{proof}
\emph{Size and location of the derivative.}
Let $h=\alpha L\ell/(A-1)$ and $t_*=Ah/\log h$. For each fixed $0<\varepsilon<1/2$, the contributions to $M$ and $M'$ from $|\log k/h-1|>\varepsilon$ are at most $B^{\alpha-c_\varepsilon}$ for some $c_\varepsilon>0$. This follows from the two factorial majorants in Lemma~\ref{opt} and the strict maximum of $z(1-\log z)$ in \eqref{identity}. Inside this range $H<k<y$ eventually, $\mu_k\sim v$, $t_k/t_*=1+O(\varepsilon)+o(1)$ and $t_*\asymp L$. Since $v=o(L)$, the first mass gives $(1+o(1))Q_k$ by the ratio of successive terms. The preceding mass is exactly $t_k/\mu_k$ times the first. Summing and letting $\varepsilon$ decrease gives $M'\sim Mt_*/v=B^{\alpha+o(1)}$.

\emph{Moving the cutoff.}
Take $y'$ to be the last prime above $y$ for which $\Delta=\sum_{y<p\le y'}1/p\le x/M'$, or $y$ if there is no such prime. The event is exactly avoidance through $y'$ given avoidance through $y$. We have $0\le x-M'\Delta\le M'/y$, and $v'=\log\log y'=v+o(1)$ by Mertens' estimate. Indeed the reciprocal mass up to $\exp(\exp(v+1))$ starting at $y$ tends to one, and $y$ exceeds every fixed power of $B$.

For uniformity take constants $0<c_-<c<c_+<1$. Every intermediate parameter $c'=\log\log u/q_A$ for $y\le u\le y'$ lies in this compact interval eventually. Thus $c_-^{(1+\eta)/\eta}\le(c')^{A/(A-1)}\le c_+$. In Section~\ref{avoid} take $0<\kappa<\min(\rho,c_-^{(1+\eta)/\eta})$ and $0<\xi<(1-c_+)/5$. These choices give the required slack in both the load bound and the transfer. Lemma~\ref{opt} is uniform there, and along the actual increment the exponent is $\alpha+o(1)$.

\emph{The small shifts.}
Throughout the increment $p_H(u)\ge\exp(-B^\zeta)$ eventually for each fixed $0<\zeta<1$. Force zero residues through $B^{\zeta/2}$ and apply the local lemma in Section~\ref{avoid} to $k\le H$. By Lemma~\ref{opt} the total forbidden weight is $B^{o(1)}$ and the load at a remaining prime is at most $B^{o(1)}/p$. The factorial estimate for $Z$ in Theorem~\ref{rel}, now with numerator $(B^{o(1)})^r$ at $r=\lceil B^\zeta\rceil$ and with the probability bound for $\zeta/2$, gives conditional expectation $O(B^\zeta)$. Restoring each new prime thus costs $O(B^\zeta/p)$ in log probability. Since $\zeta$ can be arbitrarily small,
\[
 \left|\log\frac{R_H(y')}{R_H(y)}\right|
 \ll B^{o(1)}\Delta+B^{-4}.
\]

\emph{The large shifts.}
Write $f_t(u)=\Prob(\operatorname{Pois}(u)\ge t)$ and $b_j(u)=\e^{-u}u^j/j!$. For $t\ge2$,
\[
 f'_t=b_{t-1},\qquad f''_t=b_{t-2}-b_{t-1}.
\]
The sum over $H<k<y'$ of the suprema of $|f''_{t_k}|$ along the increments is at most $B^{\alpha+o(1)}$. Indeed all means are bounded by $V=v'+O(1)\ge1$ with a suitable positive constant. The majorant $V^{t_k-2}/(t_k-2)!$ costs at most $t_k=B^{o(1)}$ times the one for $t_k-1$ in Lemma~\ref{opt}. New shifts $y\le k<y'$ start at zero with zero derivative and receive at most $\Delta$. Each old shift receives exactly $\Delta$. Taylor's formula gives
\begin{equation}\label{incrementM}
 M_{>H}(y')-M_{>H}(y)=M'\Delta+O(B^{\alpha+o(1)}\Delta^2).
\end{equation}
This also holds for any real endpoint with $\Delta=O(1/M')$ and $v'=v+o(1)$. Dividing the two estimates of Theorem~\ref{rel} now gives log survival $-x+O(B^{-\alpha+o(1)})$, as claimed.
\end{proof}

\paragraph{Choice of scale.}
The equivalent $M'\sim Mt_*/v$ gives the same limiting law, with no corresponding rate from this equivalence. The derivative of the sum over \emph{all} shifts differs from $M'$ by at most $B^{o(1)}$ by Lemma~\ref{opt}. Thus it too gives the error in Corollary~\ref{waiting}, since the relative change of scale is $O(B^{-\alpha+o(1)})$. At finite $X$ the two sums can differ substantially. For a direct comparison at two cutoffs the relative formula uses $R_H(y')/R_H(y)$ as well as the change in $M_{>H}$.

\subsection*{Counting successive witnesses on the prime scale}
The waiting law extends to the number and locations of new successful shifts. Put
\[
 D_y=\frac{y\log y}{M'}.
\]
One has $D_y/y=\exp(-(\alpha+o(1))L)$, so $D_y=o(y)$ and $D_y\to\infty$. For each $k$ let $p_k(n)$ be the $t_k$-th smallest distinct prime divisor of $n+k$ exceeding $k$, or $+\infty$ if there are too few. At $p_k$ this shift first becomes a witness.

\begin{theorem}[Poisson law for new witnesses of $G_y$]\label{process}
Condition on $G_y(n)\le A$ with $0<c<1$. For any fixed $0=x_0<x_1<\cdots<x_r$, let
\[
 N_i=\#\{k\ge3:y+x_{i-1}D_y<p_k(n)\le y+x_iD_y\}.
\]
Then $(N_1,\ldots,N_r)$ converges in law to independent Poisson variables of respective means $x_i-x_{i-1}$. In particular,
\[
 \Prob_\I\big(P^*>y+xD_y\mid G_y\le A\big)=\e^{-x}+O(B^{-\alpha+o(1)})
 \qquad (x\ge0).
\]
For each fixed $\varepsilon>0$, with conditional probability tending to one every shift counted here satisfies $|\log k/h-1|\le\varepsilon$.
\end{theorem}

\begin{proof}
Put $y_i=y+x_iD_y$. The classical prime number theorem with remainder $O(u\exp(-c_0\sqrt{\log u}))$ for $\pi(u)-\operatorname{Li}(u)$, for instance \cite[Corollary~22]{FKS}, gives for $i\ge1$
\[
 M'\sum_{y<p\le y_i}1/p=\frac{M'x_iD_y}{y\log y}\big(1+O(B^{-\alpha+o(1)})\big)=x_i+O(B^{-\alpha+o(1)}).
\]
Indeed $\sqrt{\log y}=\exp(v/2)\gg L^2$ since $v/\ell\to\infty$, so even after multiplying by $M'$ the remainder in the reciprocal sum is smaller than every fixed negative power of $B$. Over each interval $1/(u\log u)$ varies by a relative $O(D_y/y)=O(B^{-\alpha+o(1)})$. Corollary~\ref{waiting} at the resulting mass gives the asserted first-arrival error. Write $Q_k(u)$ for the one-shift Poisson tail at cutoff $u$, zero for $k\ge u$, and $\delta_{ki}=Q_k(y_i)-Q_k(y)$. By \eqref{incrementM},
\[
 \sum_{H<k<y_r}\delta_{ki}=x_i+o(1),\qquad
 0\le\delta_{ki}\le B^{-2}.
\]
The sum restricted to $|\log k/h-1|>\varepsilon$ is $o(1)$. Indeed the exterior part of the first derivative saves a fixed power of $B$ as in Corollary~\ref{waiting}, and the absolute Taylor errors sum to $o(1)$.

For each $3\le k<y_r$ choose a deterministic $j_k\in\{0,\ldots,r\}$. Uniformly in these choices,
\begin{equation}\label{mixed}
 \Prob_\I\big(p_k>y_{j_k}\ \text{for all such }k\mid G_y\le A\big)
 =(1+o(1))\exp\left(-\sum_{H<k<y_r}\delta_{k,j_k}\right).
\end{equation}
To see this, retain at each $k$ only the primes $k<p\le y_{j_k}$. The independent avoidance probability is bounded below by the one at $y_r$. The deletion bound of Theorem~\ref{rel} still holds since the factorial majorants only decrease. At each retained prime of a shift the same redraw coupling applies, and the collision bound uses only the primes retained there. Thus the chain rule for $k>H$ has an $O(B^{\alpha-2+o(1)})$ log error, with $Q_k(y_{j_k})$ in place of $Q_k$. The first $H-2$ shifts have avoidance probability between $p_H(y_r)$ and $p_H(y)$, whose ratio tends to one. Finally Lemma~\ref{crt} allows these eligibility sets, and the Bonferroni transfer is bounded as at $y_r$. In particular the same absolute error bound holds for every assignment, before averaging over assignments. Since the conditioning probability is at least $\exp(-B^{\alpha+o(1)})$ and $\sum_k\delta_{k,j_k}$ over $k>H$ is bounded, the error stays relatively negligible after conditioning. Division by the estimate at $y$ proves \eqref{mixed}. Taking $j_k=r$ outside the indicated range of shifts and zero inside proves the localisation assertion.

For $0<z_1<\cdots<z_r<1$, draw the indices $j_k$ independently of each other and of $n$, with $\Prob(j_k<i)=z_i$ for $1\le i\le r$. Given $n$ satisfying the conditioning, the chance of passing all the random cutoffs is precisely $\prod_i z_i^{N_i}$. On the right of \eqref{mixed} the sum in the exponent has variance at most $B^{-2}\sum_{k>H}\delta_{kr}=o(1)$ and mean
\[
 \sum_{i=1}^r(1-z_i)\sum_{k>H}(\delta_{ki}-\delta_{k,i-1})
 =\sum_{i=1}^r(1-z_i)(x_i-x_{i-1})+o(1).
\]
Taking expectations gives $\E\prod_i z_i^{N_i}\to \exp(\sum_i(z_i-1)(x_i-x_{i-1}))$ in the conditional law. For clarity, equal $z_i=z$ are allowed by the same construction. The bound $\Prob(\sum N_i\ge m)\le(1-\E z^{\sum N_i})/(1-z^m)$ in the conditional law gives tightness by first taking $z$ near one and then $m$ large. Every subsequential limit has the displayed generating function on an open set, which determines its coefficients by analyticity. The limiting first-arrival law also follows by taking zero witnesses for $r=1$.
\end{proof}

\section{The sharp threshold when every prime up to the cutoff counts}\label{allprime}

Write $P_r$ for the product of the first $r$ primes, $P=P_9=223092870$, and
\[
 A_0=9w(P+2).
\]
The change from $P-1$ in the unrestricted minimum of \cite[Theorem 24]{Maxima} to $P+2$ here comes from a congruence available for every finite prime cutoff.

\begin{theorem}[All primes below the cutoff]\label{full}
For every real $y\ge59$, $\min_{n\ge1}F_y(n)=A_0$. For $0<c<1$, $A_0\le A=o(\ell)$ and $y$ as in \eqref{scale},
\[
 \Prob_{[X,2X)}(F_y\le A)=\exp\{-B^{\alpha+o(1)}\},
 \qquad \alpha=c^{A/(A-1)}.
\]
This includes equality at $A_0$. In particular, at that level this is a count of exact minimizers in a moving interval.
\end{theorem}

\subsection*{The endpoint}
For $k\ge3$ one has $w(k)\omega(k-2)\le A_0$. Indeed for $r=\omega(k-2)\le3$ use $3/\e$, and for $r\ge4$ use $k\ge P_r+2$ and monotonicity. Among $4\le r<128$ the values $r w(P_r+2)$ other than $r=9$ are below $1.384$ by the finite comparisons in \texttt{floor\_check.py}. For $r\ge128$, $p_i\ge3i-5$ for $i\ge3$ gives $P_r\ge 6\cdot3^{r-2}(r-2)!$ and $\log P_r\ge r\log r$. For the last inequality, integrate $\log t$ to $r-2$ and use $(r-1)\log 3-r-2\log r>0$. Thus $r w(P_r+2)\le1+\log\log r/\log r<1.33$. Taking $n\equiv-2$ modulo every prime up to $y$ proves attainability at $k=P+2$.

Conversely, if $F_y<A_0$, the unique $k\in[3,P+2]$ with $P\mid n+k$ must be $3$ since $w(k)\ge w(P+2)$ throughout $[4,P+2]$. We show inductively that every prime through $59$ divides $n+3$. Suppose this holds through the first $i$ primes, $9\le i\le16$, and let $q=p_{i+1}$. The differences $d$ in
\[
 \{P\}\ \cup\ \{1\le d<P:\ d\text{ is divisible by a product of eight distinct primes among the first }i\}
\]
cover every nonzero residue modulo $q$. Here is the entire covering computation, with \texttt{ps} the increasing list of primes through 59.
\begin{verbatim}
from itertools import combinations
from math import prod
P = prod(ps[:9])
for i in range(9,17):
    q = ps[i]
    hits = {P % q}
    for subset in combinations(ps[:i],8):
        a = prod(subset)
        hits.update(d % q for d in range(a,P,a))
    assert set(range(1,q)) <= hits
\end{verbatim}
If $q\nmid n+3$, take $d\equiv-(n+3)\pmod q$. At $k=3+d$ there are at least nine factors if $d<P$, and at least ten if $d=P$, where $10w(P+3)>A_0$. This is impossible. Finally $17w(3)>A_0$, a contradiction at $k=3$ itself. The supplementary program encloses logarithms by reducing to $1\le x\le2$ and summing the first 40 terms of $2\sum_{i\ge0}z^{2i+1}/(2i+1)$ with $z=(x-1)/(x+1)$, bounding the remainder by $2z^{81}/(81(1-z^2))$.

\subsection*{Transferring a test with shared prime divisors}

The restriction $p>k$ ensured that intersections at different shifts used disjoint sets of primes. We replace this property by a bounded-independence theorem for Boolean circuits. The finite residue comparison of OpenAI in \cite{FiniteLaw} already uses binary encoding, a Fourier correction in the spirit of Alon, Goldreich and Mansour \cite{AGM}, and Braverman's circuit theorem. We use the same encoding and correction on progressions. The error here must be smaller than the rare probability being counted. For error $\exp(-B^\sigma)$, the linear dependence on the logarithm of the inverse error in \cite[Corollary~14]{HS} keeps the required independence order below $B$ for every fixed $\sigma<1$.

\begin{lemma}[Transfer of Boolean tests]\label{boolean}
Take primes at most $Y$ with $\log Y=B^{o(1)}$. On a progression of length at least $X^\gamma$, $\gamma>0$ fixed, with step coprime to those primes, consider a test of the residues given by a bounded-depth circuit of AND, OR and NOT gates with unbounded fan-in for AND and OR. Its inputs are assertions $n\equiv a\bmod p$. Suppose its size $S$, including the inputs, satisfies $\log(2S)=B^{o(1)}$. For any fixed $0<\sigma<1$, its probability differs from that in independent uniform residues by at most $\exp(-B^\sigma)$ for all sufficiently large $X$.
\end{lemma}
\begin{proof}
Independently at each prime, add independent uniform noise on $[0,1)$ to the least non-negative residue and divide by $p$. Take the first $m=\lceil B\rceil$ binary digits. Under the independent model these are independent fair bits. Decode a block representing $j$ by $\lfloor pj/2^m\rfloor$. A decoding error requires the original point to be within $2^{-m}$ of a boundary. Conditional on any residue this has probability at most $2p\,2^{-m}$. The union bound is $\exp(-\Omega(B))$ in both experiments. Each input assertion becomes an interval test on $m$ bits. Comparing to a fixed binary string uses an OR over the first differing position, testing a prefix and one bit by an AND. The new circuit has bounded depth and size $S'$ with $\log(2S')=B^{o(1)}$.

Choose $\sigma<\sigma'<1$. By Harsha and Srinivasan \cite[Corollary 14]{HS}, $r=(\log(2S'))^{O(1)}\lceil B^{\sigma'}\rceil=B^{\sigma'+o(1)}$ wise independence of fair bits suffices for error $\exp(-B^{\sigma'})$, taking a sufficiently large constant and rounding up. We give the correction from approximate to exact independence. Any nonconstant Walsh character on at most $r$ bits involves at most $r$ primes. Its mean under the progression law $\nu$ is bounded in modulus by $2Y^r X^{-\gamma}$, by the Chinese remainder theorem on their product and averaging over the added noise. There are at most $(1+mY)^{r+1}$ such characters. Thus the sum $D$ of the absolute means is at most $\exp(-\gamma B+o(B))$.

If $D>0$, take a probability measure with density $1-D^{-1}\sum_\chi(\E_\nu\chi)\chi$ relative to fair bits, summing over those characters. This density is nonnegative and integrates to one. Adding $D$ times this measure to $\nu$ and dividing by $1+D$ cancels all the indicated means by orthogonality. The resulting distribution is exactly $r$-wise independent and differs from $\nu$ in total variation by at most $D$. If $D=0$ no correction is needed. Applying the circuit theorem and adding the errors proves the claim.
\end{proof}

\subsection*{A lower bound at the exact floor and above}
\begin{proof}[Proof of the counting assertion in Theorem~\ref{full}]
The upper bound follows from $F_y\ge G_y$. For the reverse bound fix a small $\xi>0$ with $\alpha+4\xi<1$ throughout and take
\[
 K=\lceil B^{\alpha+\xi}\rceil,\qquad R=\prod_{p\le K}p,\qquad n\equiv-2\bmod R.
\]
This costs $\log R=O(K)$. The frozen prime count at shift $k$ is $b_k=\omega_{\le K}(k-2)$, so that $r_k=t_k-b_k\ge1$ by the endpoint proof. In the independent residue model on $K<p\le y$, first require no hit at $3\le k\le B^{\alpha/2}$. Each individual hit is a forbidden event. For $B^{\alpha/2}<k<y$ forbid every collection of $r_k$ distinct primes hitting that shift. Write $C$ for avoidance of all these events.

We verify the two estimates needed by the local lemma. Put $V=v+O(1)\ge\sum_{p\le y}1/p$. For $i=0,1$ we have
\[
 \sum_{B^{\alpha/2}<k<y}\frac{V^{r_k-i}}{(r_k-i)!}\le B^{\alpha+o(1)}.
\]
Indeed on $d\le\log k<d+1$ write $T_d=\max t_k$ in that block. Reducing the factorial index from $t_k-i$ to $r_k-i$ costs at most $z^{b_k}$, $z=\max(1,T_d/V)$. Expansion over squarefree products gives
\[
 \sum_{k<\e^{d+1},\,k\ge3}z^{b_k}
 \le \e^{d+1}\prod_{p\le K}(1+(z-1)/p)
 \le \e^{d+1}\exp(O(T_d\ell/V)).
\]
Here $d\gg L$, $T_d=t_k+O(1)$ since $A=o(\ell)$, and $t_k\to\infty$ uniformly. Thus the extra factor is absorbed in the block maximum of $(V')^{t_k-i}/(t_k-i)!$ with $V'=V\exp(C_1\ell/V)=v+O(\ell)$ for a sufficiently large constant $C_1$. The block proof of Lemma~\ref{opt} applies verbatim to that maximum times $\e^{d+1}$, since $V'/v=1+o(1)$ and the identity there uses the correspondingly rescaled $c$. This proves both estimates.

The early events contribute at most $B^{\alpha/2}V$ in total and $B^{\alpha/2}/p$ at each prime. The total probability sum is therefore at most $B^{\alpha+o(1)}$, and the load $b_p'$ at $p$ is at most $B^{\alpha+o(1)}/p$. As $p>K$, even after multiplication by $\max t_k=B^{o(1)}$ this is $o(1)$. The local lemma and deletion argument of Section~\ref{avoid} yield
\[
 \Prob_{\rm model}(C)\ge\exp(-B^{\alpha+o(1)}),\qquad
 \Prob_{\rm model}(C^{(-U)})\le\Prob_{\rm model}(C)\exp(4\sum_{p\in U}b_p').
\]
These arguments require only independence on disjoint prime sets. A prime may hit several shifts.

The test is an AND of negated collections of at most $\max t_k$ residue assertions. Its size has logarithm $O((1+\max t_k)\log(2y))=B^{o(1)}$. The same holds after deleting any primes. Lemma~\ref{boolean} with $c<\sigma<1$ transfers these estimates with negligible relative error since $\alpha\le c$. In particular the set $\A'$ on the progression satisfying $C$ has proportion at least $\exp(-O(K)-B^{\alpha+o(1)})$ in $[X,2X)$. For fixed $0<\rho<1$ and squarefree $d\le X^\rho$ supported on $K<p\le y$, impose $d\mid n+k$ and delete its primes. The remaining progression has length at least $X^{(1-\rho)/2}$ for large $X$. By the same transfer and deletion,
\[
 \Prob_{\A'}(d\mid n+k)\le (2/d)\exp(4\sum_{p\mid d}b_p').
\]

It remains to control $y\le k\le X$. Choose $\rho<1$ and $0<\rho'<\rho$ with $\rho'A_0>1$. Put $r=\lfloor\rho' r_k\rfloor$. If $r_k$ additional factors occur, their $r$ smallest have product at most $(3X)^{\rho'}\le X^\rho$. The conditional probability of this is at most $2V_1^r/r!$ where $V_1=v+O(1)$ is an upper bound for $\sum_{K<p\le y}\exp(4b_p')/p$, since $B^{\alpha+o(1)}/K=o(1)$. On $d_0\le\log k<d_0+1$ put $T=\lfloor\rho't_k\rfloor$. Reducing $T$ to $r$ costs at most $\max(1,T/V_1)^{b_k}$ since $T-r\le b_k$. The same squarefree expansion bounds the block probability sum by
\[
 2\e^{d_0+1}\max_{k\ {\rm in\ block}}
 \left(\frac{V_1^T}{T!}\right)
 \exp\big(O((1+\max T/V_1)\ell)\big).
\]
Uniformly $d_0\ge\e^v-1$, $T\sim\rho'A d_0/\log d_0$ and $\log(T/(\e V_1))\sim\log d_0$. The last exponential costs $\exp(o(T))$ since $\ell=o(v)$. Hence the bound is $\le\exp(-c_2 d_0)$ for some $c_2>0$. The sum is $o(1)$. For $k>X$ use $n+k\le3k$ and $w(k)\omega(n+k)\le1+o(1)$ by the factorial bound. Thus at least half of $\A'$ qualifies eventually. Letting $\xi$ decrease to zero proves the law.
\end{proof}

\section{Which residue classes attain the minimum?}

Let $Q_y=\prod_{p\le y}p$. The minimum is attained at $n\equiv-2\bmod Q_y$ for every $y\ge59$. We now determine exactly when this ceases to be the only class. The proof is finite and computer-assisted.

\begin{theorem}[First additional minimizing class]\label{firstextra}
For every $59\le y<24151$,
\[
 F_y(n)=A_0\quad\Longleftrightarrow\quad n\equiv-2\pmod{Q_y}.
\]
For $24151\le y<24169$ there are exactly two classes modulo $Q_y$. Both satisfy $n\equiv-2$ at every smaller prime than $24151$, and the possibilities at $24151$ are
\[
 -(n+2)\equiv0\quad\text{or}\quad20024\pmod{24151}.
\]
Both classes extend to minimizers at every larger finite cutoff by taking $n\equiv-2$ at every further prime.
\end{theorem}

\begin{proof}
At equality the first step of the endpoint proof leaves two possibilities for the shift with $P\mid n+k$, namely $3$ and $P+2$. The former is still excluded. In the eight-prime computation for $k=3$ the only possible loss of strictness would be $d=P-1$. This is coprime to $P$, whereas every product of eight primes among the first sixteen uses a prime dividing $P$. Thus $P\mid n+2$.

Write $\omega_{<q}(d)$ for the number of prime divisors of $d$ strictly smaller than $q$. Suppose every prime below $q$ divides $n+2$. If $-(n+2)\equiv s\ne0\bmod q$, the new contribution at $k=2+d$ for $d\equiv s\bmod q$ is one additional prime. Thus exactly the following nonzero classes are forbidden when $q$ is added:
\[
 \{d\bmod q:d\ge1,\ (\omega_{<q}(d)+1)w(d+2)>A_0\}\setminus\{0\}.
\]
These obstructions persist at all larger cutoffs.

Here are details of the exhaustive calculation. For $r\le2$ use $3/\e<A_0$. For $r\ge24$ we have $(r+1)w(P_r+2)<A_0$ by the integer comparisons through $127$, and then by $(129/128)1.33<A_0$. For $3\le r\le23$ take the greatest $D_r\ge P_r$ with $(r+1)w(D_r+2)>A_0$. These are initial intervals on $d\ge P_r$ since $P_3=30$. The endpoint comparisons use the log series above with 84 terms at integer scale $10^{74}$, rounding each term down and adding 85 units for the upper bound. At $r=8$ exact equality at $d=P$ gives $D_8=P-1$. The supplementary file \texttt{rigidity.txt} records all 21 integer cutoffs.

For each $r$ enumerate the squarefree products $a$ of $r$ primes up to $D_r$. Retain every positive multiple $d$ of $a$ up to $D_r$ with label the largest prime of $a$. If a difference has several labels retain the least one, denoted by $l(d)$. No prime exceeding $D_r/P_{r-1}$ is needed. Then $l(d)<q$ is exactly the test for inclusion in the preceding set before reduction. This enumeration gives $333128$ distinct differences, with largest retained label $857$. In pseudocode the remaining calculation is
\begin{verbatim}
for q in primes starting at 29:
    missing = {1,...,q-1}
    for (d,label) in the table:
        if label < q: remove d mod q from missing if present
    if missing is nonempty: report q and missing, then stop
\end{verbatim}
The first report is $24151$ with singleton $\{20024\}$. The program \texttt{rigidity.py} supplies the complete loops. The optional \texttt{coverage.cpp} accelerates only the modular reductions, with each difference checked to fit in 128 bits. A separate prime-power enumeration in \texttt{independent.py} checks the difference set and the last two primes involved.

Induction forces the zero class for $n+2$ at every smaller prime. At $24151$ the two surviving choices both work by the exact test, and $24169$ is the next prime. To see persistence when the nonzero choice is used, every difference with $(\omega(d)+1)w(d+2)>A_0$ already occurs in the table with label below $24151$. None is $20024$ modulo that prime. Hence adding zero classes at all further primes cannot introduce a violation, even if we bound the other contributions by the full $\omega(d)$.
\end{proof}

\section{A Poisson law with all primes included}\label{clock}

For $F_y$ one prime may advance many shifts at once. The state of the search at $y$ gives a way to measure subsequent arrivals without assuming independence of the old counts. Our result uses a random change of time. It includes searches at the exact minimum $A_0$.

\begin{theorem}[All-prime arrivals]\label{arrivals}
Fix $0<c<1$, let $A_0\le A=o(\ell)$ and use \eqref{scale}. Choose a fixed $\beta$ such that
\[
 \limsup_{X\to\infty}c^{A/(A-1)}<\beta<\tfrac12 .
\]
Sample $n$ uniformly on $[X,2X)$ conditional on $F_y(n)\le A$. Put
\[
 H=\lceil\exp(B^\beta)\rceil,\qquad
 r_k=t_k-\omega_{\le y}(n+k),\qquad
 S_n(u)=\sum_{3\le k\le H}\Prob\{\operatorname{Pois}(u)\ge r_k\}.
\]
Here and below $t_k=\lfloor A/w(k)\rfloor+1$ for every $k\ge3$. The function $S_n$ is known from the counts at $y$. Let $p_k^{\rm all}$ be the $t_k$-th smallest distinct prime divisor of $n+k$, assigning infinity if necessary. Give each finite arrival the time
\[
 \tau_k=S_n\left(\sum_{y<p\le p_k^{\rm all}}\frac1p\right)
\]
and put $\tau_k=\infty$ when the prime does not exist. For fixed $0=x_0<x_1<\cdots<x_j$, the counts
$\#\{k\ge3:x_{i-1}<\tau_k\le x_i\}$ converge jointly to independent Poisson variables of means $x_i-x_{i-1}$. In particular the first time has limiting survival function $\exp(-x)$ for $x\ge0$.

For each fixed $x>0$ let $u_x$ solve $S_n(u_x)=x$. With probability tending to one,
\[
 B^{-10\beta}<u_x<B^{-\delta},\qquad
 \delta=\tfrac1{10}c^{A_0/(A_0-1)}.
\]
\end{theorem}

For fixed $A$ the range is $c<2^{-(A-1)/A}$. At $A=A_0$ the upper endpoint is $0.8250404\ldots$, and for $A\to\infty$ the condition becomes $c<1/2$. These are sufficient conditions for the proof.

The clock is calculated before the new primes are exposed. For example, each shift missing one factor contributes $1-\e^{-u}$ and each missing two contributes $1-(1+u)\e^{-u}$. The proof first bounds the inverse time, then controls coincidences among new primes and finally transfers a finite approximation to the random time.

\subsection*{Transfer by disjunctive normal forms}
We use the encoding and Fourier correction of Lemma~\ref{boolean} with a different estimate for the Boolean test. Call a union of conjunctions of bit literals a disjunctive normal form (DNF). Take any fixed $\beta<\sigma<\sigma'<1/2$. For primes through $2y$, if the decoded test is a DNF of at most $N$ terms with $\log(2N)\le B^{\beta+o(1)}$, or its complement, the absolute transfer error on $[X,2X)$ is at most $\exp(-B^\sigma)$.

Indeed Bazzi's theorem \cite{Bazzi} bounds the error for $r$-wise independent fair bits by $O(N^{2.2}2^{-\sqrt r/10})$. To make this at most $\epsilon$ it suffices to use $r=O(\log^2(2N/\epsilon))$. With $\epsilon=\exp(-B^{\sigma'})$ this requires only $r=O(B^{2\sigma'})$. Thus $r\log(2y\lceil B\rceil)=o(B)$. The total Fourier correction and the decoding error in Lemma~\ref{boolean} are $\exp(-\Omega(B))$. The strict inequality $2\sigma'<1$ accounts for the range of the theorem.

Here is the size count. An interval of $m=\lceil B\rceil$-bit integers is a disjoint union of at most $2m+1$ binary prefix sets, by taking maximal dyadic subintervals. Each prefix fixes bits by a single conjunction. Thus a residue equality has at most $2m+1$ terms. A test for at least $t\le T$ distinct prime hits at one shift enumerates $t$ distinct primes and one prefix per prime, with at most $(2y(2m+1))^t$ terms. A conjunction is flattened by concatenating the chosen prefixes. Inconsistent choices give empty terms and cause no difficulty when a prime is shared.

In the proof each use of $r_k$ refers to the deficit at $y$. Let $C$ denote avoidance at $y$ on the shifts through $H$. With $T=\max_{3\le k\le H}t_k\le B^\beta$ eventually, $C^c$ has at most $H(2y(2m+1))^T$ DNF terms, with logarithm at most $B^{\beta+o(1)}$. In the independent residue model,
\begin{equation}\label{clockmass}
 \Prob(C)\ge\exp(-B^{\alpha+o(1)}),\qquad \alpha=c^{A/(A-1)}<\beta .
\end{equation}
This follows from Theorem~\ref{full} on the integers and the absolute transfer just proved.

Outside $H$, the probability on the original interval of any success through $2y$ is $\ll\exp(-c_1 B^\beta)$ for some fixed $c_1>0$. For $H<k\le X$ the union bound over products of $t_k$ primes costs at most $3(v+O(1))^{t_k}/t_k!$ per shift, by counting multiples up to $3X$. For $D=\log k\ge B^\beta$ we have $\log(t_k/(\e(v+O(1))))\ge(1-o(1))\log D$ uniformly. Thus the bound is $O(k^{-1-c_2})$ with fixed $c_2>0$ since $A\ge A_0>1$. For $k>X$ use the factorial bound as in Theorem~\ref{full}. These errors remain negligible after conditioning. All model arguments below refer only to $k\le H$.

\subsection*{Two bounds for the inverse time}
In the old residue model through $y$, write $Z_i=\#\{3\le k\le H:r_k=i\}$ on $C$. First,
\begin{equation}\label{singletons}
 \Prob(Z_1\ge B^{5\beta}\mid C)\le \exp(-B^{3\beta/2})
\end{equation}
eventually. Mark each prime in $(y/2,y]$ independently with probability $B^{-2\beta}$ and temporarily delete the marked coordinates. With probability $1-\exp(-\Omega(yB^{-2\beta}/\log y))$ their reciprocal mass is at least $c_3 B^{-2\beta}/\log y$, by the prime number theorem and the binomial tail bound. Given a configuration on the left of \eqref{singletons}, each one-short shift loses a hit with probability at most $TB^{-2\beta}$. With probability at least $1/2$ over the marks the mass bound holds and at least $\lfloor B^{5\beta}/2\rfloor$ one-short shifts remain. Conversely, reveal the marks and undeleted residues first. If there are that many one-short shifts, select that number in increasing order. At most $O(B^{11\beta})$ primes can identify two of their residues, since a difference at most $H$ has $O(B^\beta)$ distinct factors. Deleting these primes from the marked list loses negligible mass. To recover $C$, every other marked prime must miss all selected shifts. Independence bounds the probability by $\exp(-\Omega(B^{3\beta}/\log y))$. Combining the two estimates and dividing by \eqref{clockmass} proves \eqref{singletons}.

For $2\le i\le T$ a change of one residue gives
\[
 \E(Z_i\mid C)\le B^{2\beta}\E(Z_{i-1}\mid C)+o(1).
\]
Indeed discard the exceptional configurations in \eqref{singletons}, at cost at most $H\exp(-B^{3\beta/2})$. For a chosen shift of deficit $i$, change a prime in $(y/2,y]$ to hit this shift. Omit primes already hitting it and primes identifying it with a one-short shift. Only $O(T+B^{6\beta})$ primes are omitted. Every remaining change preserves $C$. Give the change weight $1/p$, so its total outgoing weight at this shift is $\gg1/\log y$. In reverse the shift has deficit $i-1$, at most $T$ primes can be undone and each has at most $p$ old residues. Comparing weights on the uniform finite product proves the estimate. Consequently $\E(Z_i\mid C)\le B^{7\beta i}$ for all $i$, and
\[
 \E(S_n(B^{-10\beta})\mid C)=o(1)
\]
by the factorial bound for a Poisson tail.

For the opposite direction put $u=B^{-\delta}$. We show
\begin{equation}\label{fast}
 \Prob(S_n(u)\le B^\delta\mid C)=o(1).
\end{equation}
Call a configuration on $C$ with this small sum deficient. It has $Z_i\le \e^u i! B^{\delta(i+1)}$. Use the block $\e^h\le k\le2\e^h$ of Section~2, which lies below $H$, and put $t=\max t_k$ on it. We have $t=Ah/\log h+O(1)\asymp L$. The total number of shifts with deficit at most $t+1$ is at most $\exp(O(L^2))$ in a deficient configuration.

For each $k$ in the block, of deficit $i$, choose $i-1$ primes from $(\exp(L^3),y]$ and change each residue to hit $k$. Omit primes already hitting $k$ and those identifying it with any other shift of deficit at most $t+1$. At most $\exp(O(L^2))$ primes are lost, by the same difference bound. Thus all choices preserve $C$ and the output has at most $2B^{2\delta}+1$ one-short shifts, including $k$. This also covers $i=1$ with the empty change.

Let $V$ be the reciprocal mass of the prime interval before omissions, so $V=v-O(\ell)\sim v$. Give each change on a set $U$ of $i-1$ primes the weight
\[
 \frac{(i-1)!}{V^{i-1}}\prod_{p\in U}p^{-1}.
\]
The outgoing weight per $k$ is $1-o(1)$ uniformly, by sampling with replacement and excluding the omitted primes and repetitions. The loss is $O((t\exp(O(L^2))+t^2)\exp(-L^3))$. For a fixed output and a fixed one-short $k$, the incoming weight is at most
\[
 \sum_{s=0}^{t-1}\binom{t-1}s s! V^{-s}
 \le (t-1)!\,V^{1-t}\e^V .
\]
Indeed each changed prime must be among the current hits, and summing over its possible old values cancels $1/p$. Comparing the two totals bounds the conditional proportion of deficient configurations by
\[
 O(B^{2\delta})\,\e^{V-h}(t-1)!\,V^{1-t}
 =B^{2\delta-\alpha+o(1)}=o(1).
\]
The equality uses the block estimate of Section~2 and $L\ell/v=o(L)$. This proves \eqref{fast}. Since $S_n$ is continuous and strictly increasing from zero to $H-2$ in the limit, the two bounds locate every fixed positive inverse time in the model.

\subsection*{Fresh primes at a fixed old configuration}
Use reciprocal mass as the parameter. Up to $u\le 2B^{-\delta}$ take all successive primes above $y$ whose cumulative reciprocal mass is at most $u$. The last mass differs by at most $1/y$ from $u$, since the mass through $2y$ is $\sim\log 2/\log y\gg B^{-\delta}$. In fact the ratio tends to infinity.

Fix any configuration on $C$. For a fixed number $l$ of distinct shifts $k_i$ and any deadlines $B^{-10\beta}\le u_i\le 2B^{-\delta}$, put $s_i=r_{k_i}$. Uniformly over these choices the conditional probability in the model that each shift arrives by its own deadline is
\begin{equation}\label{fresh}
 (1+o(1))\prod_{i=1}^l\frac{u_i^{s_i}}{s_i!}
 =(1+o(1))\prod_{i=1}^l\Prob\{\operatorname{Pois}(u_i)\ge s_i\}.
\end{equation}
To prove it omit temporarily the primes dividing any pairwise difference, at most $O_l(B^\beta)$ primes. On the rest all labels are distinct. For an upper bound count ordered choices of the required hits and divide by the factorials. For a lower bound use only distinct primes in these choices and ask for no other hits in the respective windows. The loss from omissions, endpoints and repeated primes is $o(1)$ in relative terms, since the number of draws is at most $lT$, all masses are at least $B^{-10\beta}$ before omissions and $y$ exceeds every fixed power of $B$. The additional avoidance costs a factor $1-O_l(B^{-\delta})$.

For the upper bound with the omitted primes restored, specify the nonempty subset of labels assigned to each such prime used in a witness. A prime contributes probability at most $1/p$. Removing a required hit from label $i$ raises its factorial majorant by a factor at most $T/u_i$. Summing over the subsets costs at most
\[
 \prod_{p\ {\rm omitted}}\left(1+2^l(1+TB^{10\beta})^l/p\right)=1+o(1).
\]
This proves \eqref{fresh} even when old deficits grow.

Take deadlines $u_{x_i}$ at the fixed times of the theorem, when they lie in the indicated range. Each marginal tail is $o(1)$ and its sum over shifts is exactly $x_i$. For joint factorial moments in disjoint bins, expand each bin as the difference of two cumulative tests. The total absolute error for any fixed order $l$ is $o(1)$, since the sum of the products at the last deadline is at most $x_j^l$. Repeated labels in the corresponding product of sums cost $o(1)$ by the maximum marginal bound. The factorial moments therefore converge to those of independent Poisson counts. These laws are moment determinate, giving joint convergence in the model. The same reasoning applies to deadlines with $S_n$ values converging to the stated times.

\subsection*{Reading the clock on the integer interval}
The entire old residue vector need not have nearly independent coordinates on the integers. We transfer only tests of the clock and the observed counts. Use a geometric grid from $B^{-10\beta}$ to the first point at least $B^{-\delta}$ with ratio $1+B^{-2\beta}$. It has $O(B^{2\beta}\log B)$ points and ends below $2B^{-\delta}$. Consecutive clock values have ratio at most $(1+B^{-2\beta})^T=1+o(1)$, since $u^{-s}\Prob(\operatorname{Pois}(u)\ge s)$ decreases for $s\ge1$ by its integral representation.

At each grid point simulate $R=\lceil L^4\rceil$ independent Poisson variables of mean $u$ at each shift, independently of the residues. Let $\widehat S(u)$ be the number meeting their respective deficits divided by $R$. Conditional on any old configuration in $C$, this count has mean $RS_n(u)$ and is a sum of independent indicators. At a fixed positive level $x$ the comparison $\widehat S(u)\ge x$ is correct when $|S_n(u)-x|>1/L$, except with probability $\exp(-\Omega_x(L^2))$ by Chernoff's inequalities. This bound also holds outside $[x/2,2x]$ for the mean divided by $R$. There are only $\exp(O(L))$ grid points, so the total error is $o(1)$ uniformly on $C$.

Fix the simulation outcomes. A trial with value $a$ needs at least $\max(0,t_k-a)$ old hits. For $q=\lceil Rx\rceil$, the event of passing a comparison has a DNF with at most
\[
 (HR)^q(2y(2m+1))^{qT}
\]
terms. Choose $q$ distinct trial indices, then concatenate one hit certificate for each. Here $q=O_x(L^4)=B^{o(1)}$, so the logarithm is at most $B^{\beta+o(1)}$. The event that at least a fixed number of distinct shifts have arrived by a given grid deadline has the same bound, using $R=1$, the required number for $q$ and primes through that deadline. On $C$ reaching $t_k$ is precisely arrival.

To check the first passing points and the observed counts, fix a tuple of grid indices and fixed cumulative count values. Require $C$, failure at every earlier comparison, passage at each chosen index, and the prescribed counts there. A count equal to $b$ requires passage at $b$ and failure at $b+1$. Pool all forbidden events into one union $U$, including $C^c$. The remaining required events $E_1,\ldots,E_l$ number $O_j(1)$. Use
\[
 \Prob\left(U^c\cap\bigcap_{i=1}^l E_i\right)
 =\sum_{D\subseteq\{1,\ldots,l\}}(-1)^{|D|}
 \Prob\left(\left(U\cup\bigcup_{i\in D} E_i\right)^c\right).
\]
Each union concatenates DNF lists and retains the same logarithmic bound. Thus every transferred test here uses just an AND layer and an OR layer on literals, with complements taken in probability. Summing over the disjoint tuples of first indices costs only $B^{O_j(1)}$. A missing crossing can be included by forbidding every passage at that level. The error remains $o(1)$ after division by \eqref{clockmass}. All bounds are uniform in the fixed simulations and hence survive averaging.

In particular comparisons at fixed levels $x/2$ and $2x$ at the two endpoints transfer the inverse-time bounds to the integers, using the actual endpoint $B^{-\delta}$ as an extra grid point. With probability tending to one in the model, the first passing point for each $x_i$ has true clock value $x_i+o(1)$ by the ratio bound. The simulations depend on no fresh primes. Thus the preceding factorial moment calculation gives the joint Poisson limit for the observed bins at the simulated deadlines in the model. By transferring the tests of fixed cumulative counts this holds on the integers as well.

Finally take simulated deadlines for the levels $x_i-\epsilon$ and $x_i+\epsilon$, with $\epsilon$ small enough that all levels are positive and ordered. On the integers these bracket the true deadlines with probability tending to one, by the uniform simulation estimate and the ratio bound. The limiting probability of an arrival in any bracketing interval is at most $2j\epsilon$ by the joint limit just proved. Let $\epsilon$ decrease to zero and restore the shifts beyond $H$ by the initial tail bound. This proves Theorem~\ref{arrivals}.

\begin{corollary}[Size of the next prime interval]\label{deterministic}
Keep the hypotheses of Theorem~\ref{arrivals}, write $y(t)=\exp(\exp(v+t))$ and, at each $0\le t\le1$, use the uniform law on $[X,2X)$ conditional on $F_{y(t)}\le A$. Let $P(t)$ be the first prime after $y(t)$ at which $F$ with that prime cutoff exceeds $A$, or infinity if there is none. For every fixed $\epsilon>0$,
\[
 B^{-2\alpha-\epsilon}<\frac{P(t)-y(t)}{y(t)}<B^{-\alpha+\epsilon}
\]
with probability tending to one uniformly in $t$. Outside a set of $t$ of measure $o(1)$, the lower bound can be replaced by $B^{-\alpha-\epsilon}$, still with probability tending uniformly to one.
\end{corollary}
\begin{proof}
It suffices to take small $\epsilon$. All estimates above hold uniformly when $v$ is replaced by $v+t$, $0\le t\le2$. Indeed the block parameter becomes $c+O(1/q_A)$, changing $\alpha$ by $o(1)$. For the lower bound on the probability of the conditioning, sandwich the moving cutoff by the fixed parameter $c+\eta$ for each sufficiently small fixed $\eta>0$ in Theorem~\ref{full}, then let $\eta$ tend to zero. The remaining estimates have fixed slack.

We first work in reciprocal mass. Fix a sufficiently small $\xi>0$ with $6\xi<\epsilon$ and $2\xi<\min(\beta-\limsup_{X\to\infty}\alpha,\delta)$. For the upper bound in mass, repeat \eqref{fast} with $u=B^{-\alpha+\xi}$ and with any fixed $M_0>0$ in place of the bound $B^\delta$ on the sum. The number of one-short shifts in an output is at most $1+O(M_0 B^{\alpha-\xi})$ and the number of forbidden primes is still at most $\exp(O(L^2))$. Thus the final ratio is $O_{M_0}(B^{-\xi+o(1)})$. Hence the clock there exceeds any fixed level with probability tending to one.

For the lower bound in mass we give the parameter details of the deletion argument. In the model keep just the shifts through $H'=\lceil\exp(B^{\alpha+\xi})\rceil$ and condition on avoidance there. The discarded shifts through $H$ have negligible chance of success even up to $2y(t)$, after conditioning, by the same factorial tail as after \eqref{clockmass} (the model needs no factor $3$). Now $T'\le B^{\alpha+\xi}$. Mark with probability $B^{-\alpha-2\xi}$, testing whether $Z_1$ for this shorter list reaches $B^{2\alpha+4\xi}$. A one-short shift loses a hit with probability at most $B^{-\xi}$. In the reverse exposure the selected half-list times the marked reciprocal mass is at least $B^{\alpha+2\xi-o(1)}$. The collision loss is negligible since all list sizes used here are polynomial in $B$. Thus the conditional exceptional probability is at most $\exp(-B^{\alpha+3\xi/2})$, negligible even multiplied by $H'$. The one-prime change now costs $O(T'\log y(t))\le B^{\alpha+2\xi}$ per step. Consequently the conditional expectation of $Z_i$ is at most $2B^{2\alpha+4\xi}(2B^{\alpha+2\xi})^{i-1}$. At reciprocal mass $B^{-2\alpha-5\xi}$ the sum of these bounds times $u^i/i!$ is $o(1)$. By the union bound on fresh hits, success by then has probability $o(1)$. This proves the lower estimate in mass with loss $5\xi$.

The two deterministic deadline tests transfer by the DNF estimate. For the upper estimate one may use the simulated comparison at the additional grid point $B^{-\alpha+\xi}$ and Theorem~\ref{arrivals}, taking $M_0$ arbitrarily large. Equivalently, in the model restrict to shifts with marginal probabilities summing to $M_0+o(1)$ there and use \eqref{fresh} for zero arrivals, then transfer that zero-arrival event on the full list. Such a sublist exists whenever the clock exceeds $M_0$, since each marginal is $o(1)$. In either proof all bounds are uniform. The prime number theorem with the remainder used for Theorem~\ref{process} gives reciprocal mass $(1+o(1))z/\log y(t)$ through $y(t)(1+z)$ for $z=B^{-\gamma}$ with $\gamma$ in a compact subset of $(0,\infty)$. Since $\log y(t)=B^{o(1)}$, taking $\xi$ with $6\xi<\epsilon$ proves the first assertion.

Finally write $f(t)=-\log\Prob_{[X,2X)}(F_{y(t)}\le A)$, so $f$ is increasing and $f(2)\le B^{\alpha+o(1)}$. For $h=B^{-\alpha-\epsilon/2}$,
\[
 \int_0^1(f(t+h)-f(t))\,dt\le h f(2)=o(1).
\]
Except on a set of measure $o(1)$ the increment is uniformly $o(1)$ by Markov's inequality. The conditional probability of no success through $y(t+h)$ is exactly the exponential of the negative increment, and $y(t+h)/y(t)-1\ge h$. This proves the second assertion.
\end{proof}

\paragraph{What remains open.}
The restriction $\limsup\alpha<1/2$ in Theorem~\ref{arrivals} comes from the use of a uniform bound for arbitrary DNFs. The enumeration for $C^c$ lists witnesses for $H-2$ shifts, giving a term budget with logarithm $B^{\beta+o(1)}$. We take $\beta>\limsup\alpha$ to discard the remaining shifts after conditioning and seek absolute error $\exp(-B^\sigma)$ with $\sigma>\beta$.

To see the obstruction, put $q=\lfloor B^\beta\rfloor$ and take the OR of the odd-parity tests on $q$ disjoint blocks of $q$ bits. This is a DNF with $q2^{q-1}$ terms, within the budget above. Conditioning fair bits on even total parity preserves $(q^2-1)$-wise independence, since every proper subset is still uniform. Yet the probability that all blocks have even parity doubles from $2^{-q}$ to $2^{1-q}$. The error $2^{-q}$ exceeds the target. This is the depth-two case of the lower bound attributed to Mansour in \cite[p.~2]{HS}.

Thus even a sharp uniform DNF theorem needs at least $q^2$-wise independence here. The Fourier correction in Lemma~\ref{boolean} uses $r\log(2y\lceil B\rceil)=o(B)$, which excludes $r\ge q^2$ for $\beta\ge1/2$. Extending this range calls for exploiting the structure of the residue tests or changing the transfer or truncation argument. Whether the arrival law holds for every fixed $c<1$, and whether the clock for $F_y$ can be replaced by a deterministic one, remain open. Neither arrival law rules out bounded unrestricted values along a sparse sequence of integers.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}